\documentclass[12pt]{article}
\usepackage{mathrsfs}
\usepackage{amsmath}
\usepackage{amssymb}
\usepackage{amsfonts}
\usepackage{mathtools}
\usepackage[top=2cm,bottom=2cm,left=2.5cm,right=2cm]{geometry}
\usepackage{amsthm}
\usepackage{enumitem}
\usepackage{tikz-cd}
\usepackage[T1]{fontenc}
\usepackage{xcolor}
\usepackage[bottom]{footmisc}
\usepackage[affil-it]{authblk}
\usepackage[colorlinks=true,allcolors=blue]{hyperref}
\usepackage{bookmark}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\newcommand{\D}{\mathbb D}
\newcommand{\C}{\mathcal C}
\newcommand{\F}{\mathcal F}
\newcommand{\G}{\mathcal G}
\newcommand{\K}{\mathcal K}
\newcommand{\M}{\mathcal M}
\newcommand{\W}{\mathcal W}
\newcommand{\sSet}{\mathsf{sSet}}
\newcommand{\ND}{N_{\D}}
\newcommand{\pos}{\operatorname{Pos}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\into}{\hookrightarrow}
\newcommand{\epito}{\twoheadrightarrow}
\newcommand{\disc}{\operatorname{disc}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\ev}{\operatorname{ev}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Map}{\operatorname{Map}}

\title{Dedekind cubical sets without the axiom of choice}
\author{Zhenyu Sun}
\date{}
\hypersetup{pdftitle={Dedekind cubical sets without the axiom of choice},pdfauthor={Zhenyu Sun}}

\begin{document}
\maketitle

\begin{abstract}
In ZF, triangulation of Dedekind cubical sets is a Quillen equivalence
both as a left and as a right adjoint for the constructive Kan--Quillen
structure. Cubical cofibrations are all monomorphisms and open boxes
define the fibrations. Triangulation preserves spaces of lifts up to
homotopy, even with prescribed restrictions. The key lifting theorem
holds in IZF. We extend Buchholtz's induction on the size of a finite
poset to families with a common finite bound, so all cubes of a given
dimension enter at once. Passing from a horn-filling
operation to prism lifting for arbitrary monomorphisms is equivalent
over IZF to excluded middle. Over ZF, choice is equivalent to the
existence of any model structure on simplicial sets whose cofibrations are
precisely the monomorphisms and in which every pointwise Kan map is
a fibration.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Every nonempty finite chain is a retract of a cube. Consequently one can evaluate
a Dedekind cubical set on chains, and the result is a simplicial set.
Right Kan extension assigns to a simplicial set one square for each
pair of triangles agreeing along their common diagonal. For a cubical
set $A$ the resulting comparison map
\[
                  \eta_A\colon A\longrightarrow RTA
\]
records all the simplices in each cube. When $A$ has fillers for open
boxes, how much of $A$ can be recovered from these records?

Streicher and Weinberger related this question to the comparison
between the type-theoretic and test model structures
\cite[\S5]{SW}. In a lecture in Ljubljana, Buchholtz gave a proof
of the classical comparison using choice. He observed that, for a
subquotient of the cubical nerve of a finite poset, one can induct on
the number of vertices of the poset. He asked whether excluded middle
alone suffices for the comparison \cite[slides 11--18 and 23]{Buchholtz}.
We give an affirmative answer in Zermelo--Fraenkel set theory (ZF).
The formulation of the simplicial lifting condition matters to the answer.

\subsection{The comparison}

Write $B_m=[1]^m$, where $[n]=\{0<\cdots<n\}$. Let $\D$ have as objects
the $B_m$ for $m\geq 0$ and as morphisms all order-preserving maps.
Put $\C=\mathsf{Set}^{\D^{\op}}$ and $I=yB_1$, with $y$ the Yoneda
embedding. We write $\M$ for the monomorphisms in $\C$ and $\F$ for
the maps with the right lifting property against all inclusions
\begin{equation}\label{I:box}
 (K\times\{e\})\cup(A\times I)\ \into\ K\times I,
 \qquad A\into K\text{ in }\M,\quad e=0,1 .
\end{equation}
We call the members of $\F$ \emph{open-box fibrations}. The parameter $K$ can
be any cubical set. We use $\M^\pitchfork$ for the maps with the
right lifting property against every monomorphism.

Let $\K$ be Henry's constructive Kan--Quillen model structure on
$\sSet$ \cite{HenryKQ} and $W_s$ its class of weak equivalences. In this structure
a fibration admits a function assigning fillers to all its horn
problems. We specify this convention below.
Triangulation $T\colon\C\to\sSet$ preserves colimits and sends $yB_m$
to $\Delta[1]^m$. It has adjoints $L\dashv T\dashv R$, recalled in
Section~\ref{sec:adj}. Set $\W=T^{-1}W_s$.

\begin{theorem}[Comparison in ZF]\label{thm:main}
The cofibrations $\M$, fibrations $\F$ and weak equivalences $\W$
give a model structure on $\C$ with functorial factorizations.
Both adjunctions
\[
 L\colon \K\rightleftarrows\C:T,\qquad
 T\colon \C\rightleftarrows\K:R
\]
are Quillen equivalences. For every $X$ the maps $LTX\to X$ and
$X\to RTX$ belong to $\W$. For every $p\colon E\to Y$ in $\F$ the map
\begin{equation}\label{I:relunit}
             (p,\eta_E)\colon E\longrightarrow Y\times_{RTY}RTE
\end{equation}
is an $I$-homotopy equivalence over $Y$.
\end{theorem}

Here an $I$-homotopy over $Y$ is a map $H\colon X\times I\to Z$ over
$Y$ with the structure map of the cylinder constant in the $I$-coordinate.
In particular, if $A$ is fibrant, the unit $\eta_A$ has a homotopy
inverse. The relative statement admits a refinement. For $K\to Y$ we
can compare spaces of lifts to $E$ even when the lift is prescribed
on a subobject of $K$ (Corollary~\ref{cor:map}).

\subsection{Where choice might enter}

We use the formulation of Gambino, Sattler and Szumi{\l}o
\cite[p.~3, Propositions 1.2.7 and 1.4.4, Theorem 3.3.8]{GSS},
with numbering as in the arXiv version. A simplicial map is a
fibration precisely when it admits a \emph{horn-filling operation},
a function assigning a solution to every lifting problem for the map
against any $\Lambda^k[n]\into\Delta[n]$, $n>0$. Trivial fibrations
are characterized by the corresponding \emph{boundary-filling operation}
for $\partial\Delta[n]\into\Delta[n]$, $n\geq 0$. Morphisms need not
preserve chosen fillers. Moss \cite[Remark~37]{moss} identified
the need for simultaneous horn fillers in passing to strong anodyne
extensions. Here we also ask what the existence of the model structure
alone forces when only separate fillers are required. In ZF excluded middle makes every simplicial
monomorphism a cofibration. Thus one may test membership in $W_s$ by
applying a functorial fibrant replacement and asking whether the
resulting map of Kan complexes is a simplicial homotopy equivalence
\cite[Lemmas 3.3.1 and 3.3.5]{GSS}.

A cubical set is the union of the images of its cubes. Adding them one
by one would require an ordering suitable for transfinite recursion.
Instead, for each $n$ we take the image of
\begin{equation}\label{I:eval}
                  \coprod_{x\in X(B_n)}yB_n\longrightarrow X
\end{equation}
all at once. Cubes with different labels $x$ may
become equal on restriction. We allow the target poset to vary
with the label as well. The induction parameter is a common finite
bound on the sizes of the targets. In \eqref{I:eval} that bound is
$2^n$, whatever the cardinality of $X(B_n)$.

Even with this bound, knowing that a lift on one stage
\emph{can} be extended to the next does not give a sequence of
compatible lifts. We construct an operation on each stage from its
presentation. For the operation to respect a previously prescribed
lift we need a little more than the original lifting problem. We keep
all simplicial boundary problems with the same cubical parameter.
Their one-dimensional part already compares two different lifts.

Sections~\ref{sec:relative} and \ref{sec:induction} give the resulting
reflection theorem. It holds in intuitionistic Zermelo--Fraenkel set
theory (IZF) with all monomorphisms allowed in \eqref{I:box}.
Buchholtz's constructive comparison
\cite[slides 17--21]{Buchholtz} uses levelwise decidable
monomorphisms. The reflection theorem here assumes all boxes for
$p$ and a boundary operation for $Tp$. It gives neither a comparison
for that smaller class of boxes nor inverses natural in algebras of
fillers. For simplicial prisms, we identify exactly the role of
excluded middle in passing from individual simplices to arbitrary
monomorphisms. In Section~\ref{sec:paths} the reflection theorem
turns the relative unit into a means of solving lifting problems
strictly. This gives the model structure in Section~\ref{sec:model}.
Section~\ref{sec:choice} explains why replacing the horn-filling
operation by separate existence statements changes the strength of
the theorem.

\section{From boxes to horns and back}\label{sec:adj}

The embedding $[n]\into B_n$ sends $k$ to the vector with its first
$k$ entries equal to $1$ and the rest $0$. Summing the entries defines
a monotone retraction. Thus we have a fully faithful inclusion
$j\colon\Delta\to\operatorname{Kar}(\D)$ into the idempotent completion.
A presheaf on $\D$ extends to this completion by taking the image of
each idempotent. This is a canonical splitting in sets. With this
identification the adjoints are
\[
          L=j_!\dashv T=j^*\dashv R=j_*,
          \qquad TL\cong\id,\qquad TR\cong\id
\]
by full faithfulness, as in \cite[Theorems 2.1 and 3.1]{Sattler} and
\cite[\S\S 2--3]{SW}. In particular $T$ preserves limits and colimits.
For a poset $Q$ put $\ND(Q)(B_m)=\pos(B_m,Q)$ and write $N$ for
the ordinary nerve. Evaluation on representables gives
\[
 D_n:=L\Delta[n]=\ND([n]),\quad T(yB_m)=NB_m,\quad
 (RZ)(B_m)=\sSet(NB_m,Z).
\]
Let $S_n=L\partial\Delta[n]$. The elements of $S_n$ are the
nonsurjective maps to $[n]$, and those of $L\Lambda^k[n]$ are the
maps missing some $i\ne k$. Indeed $L$ carries the presentations by
faces to colimits, and a map factoring through two faces factors
through their intersection. Both subobjects thus embed in $D_n$.

\subsection{A single lifting problem for each endpoint}

Fix $p\colon E\to Y$ in $\F$. Although \eqref{I:box} only requires
a lift in each square, two such lifts suffice to define an operation
on all boxes for $p$. For a fixed endpoint $e$ let $P_e(B_m)$ be the set of triples
$(S,a,b)$ consisting of a sieve $S\subseteq yB_m$ and maps
\[
 a\colon (yB_m\times\{e\})\cup(S\times I)\longrightarrow E,\qquad
 b\colon yB_m\times I\longrightarrow Y
\]
with $pa$ the corresponding restriction of $b$. Pulling back the
sieve and restricting the maps defines a presheaf $P_e$. Let
$V_e\subseteq P_e$ consist of the triples with maximal sieve. Evaluation
gives a square
\[
\begin{tikzcd}[column sep=3em]
 (P_e\times\{e\})\cup(V_e\times I)\arrow[r]\arrow[d,hook]
     &E\arrow[d,"p"]\\
 P_e\times I\arrow[r]\arrow[ur,dashed]&Y .
\end{tikzcd}
\]
For example, at a triple with maximal sieve and a generalized time $t$
the upper map evaluates $a$ at $(\id_{B_m},t)$.
Any square against \eqref{I:box} yields a map $K\to P_e$ sending
$x\colon yB_m\to K$ to the sieve $x^{-1}A$ with the restricted data.
The inverse image of $V_e$ is $A$. Restricting the dotted lift along
$K\times I\to P_e\times I$ therefore solves the original square,
compatibly with further restriction of parameters.

Fix one such lift for each of the two endpoints. This uses finite
existential elimination for the single map $p$. We call the resulting
rule the \emph{box operation} of $p$.

\subsection{Filling horns with parameters}

\begin{lemma}\label{lem:horn}
In IZF, the box operation for $p$ gives a horn-filling operation for
$Tp$. More generally, put
\[
 M_K=T(E^K),\qquad N_K=T(Y^K),\qquad q_K=T(p^K)\colon M_K\to N_K.
\]
For every monomorphism $A\into C$ in $\C$ it gives a horn-filling
operation for
\begin{equation}\label{I:rho}
            \rho\colon M_C\longrightarrow M_A\times_{N_A}N_C .
\end{equation}
\end{lemma}

\begin{proof}
Under $L\dashv T$ a horn problem for $Tp$ has the form
$a\colon L\Lambda^k[n]\to E$ over $b\colon D_n\to Y$. On $[n]$ use
the two inequalities
\[
            \operatorname{const}_k\ \leq\ \max(-,k)\
                         \geq\ \id_{[n]} .
\]
An inequality $f\leq g$ defines a monotone map $[n]\times[1]\to[n]$
with endpoints $f,g$. The induced $I$-homotopies preserve the horn,
since the image of a generalized point can gain only the value $k$.
The vertex $k$ lies in the horn. Start with the constant lift $a(k)$
over $b\operatorname{const}_k$. Along each homotopy $H$ use $bH$ below
and $aH$ on the horn. Apply the box operation first from $0$, then
from $1$. The last endpoint gives the required extension over $D_n$.

For the relative assertion apply this construction to
$E^C\to E^A\times_{Y^A}Y^C$. Its box problems for $U\into V$ transpose
to box problems for $p$ with parameter inclusion
\[
               (U\times C)\cup(V\times A)\into V\times C .
\]
The prescribed box operation therefore works for this map too.
Applying $T$ gives \eqref{I:rho}, since $T$ preserves pullbacks.
\end{proof}

In particular $(M_K)_n$ consists of maps $D_n\times K\to E$.
Triangulation sends each such map to a map $\Delta[n]\times TK\to TE$.
We have no reason yet to identify these two kinds of data. We return
to this comparison in Corollary~\ref{cor:map}.

\subsection{The prism}

For a simplicial monomorphism $A\into K$ consider
\begin{equation}\label{I:prism}
  (K\times\{e\})\cup(A\times\Delta[1])\into K\times\Delta[1].
\end{equation}
First take $A=\partial\Delta[n]$ and $K=\Delta[n]$. The maximal
simplices of the prism are
\[
 \sigma_j=((0,0),\ldots,(j,0),(j,1),\ldots,(n,1)),\quad 0\leq j\leq n.
\]
From $e=0$ attach them in decreasing order of $j$ along the horn
missing face $j$. From $e=1$ take increasing order and omit face
$j+1$. To check the first order, deleting any vertex other than the
two at $j$ misses a value of the first coordinate and hence gives
a side face. Deleting $(j,1)$ gives the shared face with $\sigma_{j+1}$
or the initial base for $j=n$. Deleting $(j,0)$ gives the shared face
with $\sigma_{j-1}$ or the final base for $j=0$. This also verifies
the reverse order and includes $n=0$. The construction uses only
decidable finite data, so this case works in IZF.

\begin{proposition}\label{prop:boxes}
In ZF the following are equivalent for a simplicial map $f$.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item $f$ admits a horn-filling operation.
\item $f$ has the right lifting property against every \eqref{I:prism}.
\item $Rf$ belongs to $\F$.
\end{enumerate}
\end{proposition}

\begin{proof}
To deduce (ii) from (i), use excluded middle to attach in each dimension all
nondegenerate simplices of $K$ outside $A$. Uniqueness in the
Eilenberg--Zilber decomposition identifies each step as a pushout of
a coproduct of boundary inclusions. Over each new simplex perform
the finite construction above with the same horn operation. Recursion
on dimension supplies a lift. The same skeletal argument converts
a boundary-filling operation to lifts against all monomorphisms.
To deduce (iii) from (ii), transpose a cubical problem along $T\dashv R$.
Its left leg becomes \eqref{I:prism} since $T$ preserves monomorphisms,
products, unions and endpoints. Finally, given (iii), apply
Lemma~\ref{lem:horn} to $Rf$ and use $TRf\cong f$.
\end{proof}

The use of excluded middle in the skeletal argument can be
detected on a single edge. For a set $S$ write $J(S)$ for the nerve
of the groupoid with objects $S$ and exactly one arrow between any
two objects. Thus $J(S)_n=S^{n+1}$ and a map $K\to J(S)$ is just
a function $K_0\to S$.

\begin{proposition}\label{prop:em}
Over IZF each of the implications \textup{(i)}$\Rightarrow$\textup{(ii)}
and \textup{(i)}$\Rightarrow$\textup{(iii)} of
Proposition~\ref{prop:boxes}, asserted for all $f$, is equivalent to
excluded middle. To deduce excluded middle it suffices to test
$f\colon J(1+P)\to\one$ for all $P\subseteq 1$.
\end{proposition}

\begin{proof}
Write $*$ for the left summand of $1+P$. Fill a horn by retaining
all prescribed vertices and using $*$ for the missing vertex in
dimension one. This defines a horn operation. In fact, use $*$ in
dimension zero to obtain a boundary operation as well.

Take the constant simplicial subobject $P\into\one$ as parameter
and $e=0$ in \eqref{I:prism}. At time $0$ give the vertex $*$,
and at time $1$ over $p\in P$ give $\operatorname{inr}(p)$.
These vertex data define the map on the entire source of the prism.
Condition \textup{(ii)} extends it. Condition \textup{(iii)} gives
the same extension by adjunction, since this prism is the image
under $T$ of the cubical box on the constant inclusion $P\into\one$.
The final vertex $s\in 1+P$ satisfies
$s=\operatorname{inr}(p)$ for every $p\in P$. In the left summand
this forces $P$ to be empty. In the right summand it exhibits an
element of $P$. Apply this to $P=\{x\in 1\mid\varphi\}$ for any
proposition $\varphi$. The converse follows from
Proposition~\ref{prop:boxes}.
\end{proof}

\section{Preserving a lift already constructed}\label{sec:relative}

We work in IZF through the end of Section~\ref{sec:induction}. Fix
$p\colon E\to Y$ in $\F$, a box operation for $p$, and a boundary-filling
operation for $Tp$. Our aim is to lift against every cubical
monomorphism. We begin with the special case $\varnothing\into K$,
but strengthen its conclusion so that a solution can be used on
the overlap of two pieces.

For a cubical set $K$ write $\G(K)$ for the set of boundary-filling
operations for $q_K$. By adjunction, an element of $\G(K)$ assigns a
dotted arrow to every square
\begin{equation}\label{I:good}
\begin{tikzcd}[column sep=3.6em]
 S_n\times K\arrow[r,"a"]\arrow[d,hook]&E\arrow[d,"p"]\\
 D_n\times K\arrow[r,"b"]\arrow[ur,dashed]&Y
\end{tikzcd}
 \qquad (n\geq 0).
\end{equation}
For $n=0$ this is a lift of $K\to Y$. For $n=1$ it includes the
problem of joining two lifts over the same map by a homotopy. We
will construct elements of $\G(K)$ from presentations of $K$.
No naturality in the presentation is required.

\begin{lemma}[Contraction to a discrete set]\label{lem:disc}
Write $\disc J$ for the constant presheaf on a set $J$.
Given maps $s\colon\disc J\to K$, $r\colon K\to\disc J$ and a
homotopy $H\colon K\times I\to K$ from $sr$ to $\id_K$, we can
construct an element of $\G(K)$.
\end{lemma}

\begin{proof}
For the parameter $\disc J=\coprod_J\one$ apply the fixed boundary
operation for $Tp$ to each component. In \eqref{I:good} restrict the
problem along $s$, solve it there and pull the solution back along $r$.
It now lies over $b(\id\times H_0)$. Use the box for
$S_n\times K\into D_n\times K$ with base $b(\id\times H)$, side
$a(\id\times H)$ and this initial solution. Its final face solves the
given problem.
\end{proof}

\begin{lemma}[Relative extension]\label{lem:relative}
Given $A\into C$ and elements of $\G(A)$ and $\G(C)$, one can
construct a boundary-filling operation for \eqref{I:rho}.
Equivalently, when solving \eqref{I:good} on $C$ one can preserve a
specified solution on $D_n\times A$.
\end{lemma}

\begin{proof}
In simplicial notation the data are a base $b\colon\Delta[n]\to N_C$,
a boundary $v\colon\partial\Delta[n]\to M_C$ and a prescribed lift
$a\colon\Delta[n]\to M_A$ over $b|_A$ with boundary $v|_A$.
Use the operation on $C$ to get some lift $w$ of $b$ extending $v$.
On $A$ we now have two lifts $w|_A$ and $a$ with the same boundary.

To compare them, apply the operation on $A$ along the inclusion
\[
 (\partial\Delta[n]\times\Delta[1])\cup
    (\Delta[n]\times\partial\Delta[1])
         \into \Delta[n]\times\Delta[1].
\]
The base $b|_A$ and sides $v|_A$ are constant in time, and the ends
are $w|_A$ and $a$. This gives a homotopy $H$ between the two lifts.
Here the full boundary of the prism can be filled by adjoining the
remaining nondegenerate simplices in order of dimension. The simplices
to be adjoined are strict chains in $[n]\times[1]$ meeting both levels
and projecting onto $[n]$. These tests are decidable. Attach all remaining
simplices of the same dimension simultaneously. Their intersections
lie in the preceding skeleton, so the fixed boundary operation on
each simplex gives a unique glued map.

We can now transport $w$ along $H$ without changing $v$. Lift in
\[
\begin{tikzcd}[column sep=2.1em]
 (\Delta[n]\times\{0\})\cup(\partial\Delta[n]\times\Delta[1])
    \arrow[r,"{(w,v)}"]\arrow[d,hook]& M_C\arrow[d,"\rho"]\\
 \Delta[n]\times\Delta[1]\arrow[r,"{(H,b\operatorname{pr}_1)}"]
    \arrow[ur,dashed]&M_A\times_{N_A}N_C .
\end{tikzcd}
\]
Lemma~\ref{lem:horn} and the finite prism construction suffice.
At time $1$ the restriction is exactly $a$.
\end{proof}

The two prisms in this argument live entirely in simplicial sets.
In particular the argument requires no formula for
$L(\Delta[n]\times\Delta[1])$.

\begin{corollary}[Gluing]\label{cor:glue}
For $A\into C$ and any $A\to B$, elements of $\G(A),\G(B),\G(C)$
determine an element of $\G(C\amalg_A B)$. For a sequence
$X_0\subseteq X_1\subseteq\cdots$ a sequence of elements
$\gamma_n\in\G(X_n)$ determines an element of $\G(\bigcup_n X_n)$.
\end{corollary}

\begin{proof}
In the pushout first solve on $B$, then use Lemma~\ref{lem:relative}
on $C$ with the induced solution on $A$. Products preserve pushouts,
so the solutions glue. In the union start with $\gamma_0$ and extend
at each successor stage by the same lemma using $\gamma_n$ and
$\gamma_{n+1}$. Recursion yields a strictly compatible sequence.
\end{proof}

\section{Induction on a common bound}\label{sec:induction}

\subsection{Which identifications survive a contraction?}

For one finite poset, the interval example, deletion of missed
values, the sliding identity and the separation of the remaining
identifications into two pieces are due to Buchholtz
\cite[slides 12--16]{Buchholtz}. To see what changes for a family,
we first recall the example.

The interval contracts by $h(z,t)=z\wedge t$. Consider the pushout
\[
\begin{tikzcd}[column sep=3.8em]
 \partial I \ar[r,hook]\ar[d] & I\ar[d]\\
 \one \ar[r,hook] & I\amalg_{\partial I}\one .
\end{tikzcd}
\]
Here $\partial I=\{0\}\amalg\{1\}$. Triangulation gives the simplicial
circle. One can see directly why $h$ fails to descend. In degree one
the constant maps $0,1$ become equal in the quotient. With generalized
time $t=\id_{[1]}$ their images under $h$ are $0$ and the identity
edge, still distinct in the quotient.

Both maps responsible for the failure miss a vertex. Buchholtz's
observation is that identifications between \emph{surjective} maps
to a fixed finite poset behave differently \cite[slides 12--16]{Buchholtz}.
We will need the same observation for maps to different posets.
Their minima need not agree. After performing the identifications
we keep all the resulting minima, which explains the discrete set
in Lemma~\ref{lem:disc}.

\begin{lemma}[Bounded families]\label{lem:family}
Let $J$ be a set and $(Q_i)_{i\in J}$ a family of posets whose
underlying sets each admit a bijection with a finite ordinal of size
at most $d$. From a presentation
\begin{equation}\label{I:pres}
     S\ \subseteq\ \coprod_{i\in J}\ND(Q_i),\qquad q\colon S\epito X
\end{equation}
one can construct an element of $\G(X)$. The epimorphism is allowed
to identify elements with different labels. No family of bijections
with finite ordinals is part of the data.
\end{lemma}

\begin{proof}
We give a recursion on $d$. If $d=0$, all the $Q_i$ are empty.
Every $B_m$ is inhabited, so $S=X=\varnothing$ and there is a unique
operation. Suppose $d>0$.

\smallskip
\noindent\emph{Reducing the bound.}
Call a cube $(i,u)$ of $S$ \emph{full} if $u\colon B_m\to Q_i$ is
surjective. Fullness is decidable for each such cube. Indeed, a
bijection for this one $Q_i$ suffices to test whether every value
occurs, and the answer is independent of the bijection. In the negative
case some value is missed. Let $P\subseteq S$ be the subpresheaf of
nonfull cubes, and write $S_i$ for the $i$th component of $S$.
Forgetting a missed value gives an epimorphism
\begin{equation}\label{I:small}
 \coprod_{\substack{i\in J\\a\in Q_i}}
 \bigl(S_i\cap\ND(Q_i\setminus\{a\})\bigr)\ \epito\ P .
\end{equation}
All possible missed values occur on the left. We need no choice
of one value for each cube. If $P'\subseteq P$ maps onto $Z$, take
the inverse image of $P'$ in \eqref{I:small} and compose the resulting
epimorphism with $P'\epito Z$. This is a presentation of $Z$ with bound
$d-1$. In particular the recursion supplies an operation on $B=q(P)$.

\smallskip
\noindent\emph{The quotient generated by full cubes.}
Let $U\subseteq S$ be generated by all the full cubes. For each label
$i$ occurring in $U$, the poset $Q_i$ has a least element $b_i$.
Indeed, every full $u$ with that label takes $0$ to this element.
Uniqueness defines $b_i$ on the set of occurring labels without a
choice of $u$. Define
\[
                 h_i(z,0)=b_i,\qquad h_i(z,1)=z .
\]
This is monotone on $Q_i\times[1]$. For $u$ full and
$g\colon B_\ell\to B_m$, $t\colon B_\ell\to[1]$ we have
\begin{equation}\label{I:slide}
   h_i(ug,t)=u(g\wedge t),\qquad
              (g\wedge t)_j(x)=g_j(x)\wedge t(x).
\end{equation}
For $t(x)=0$ both sides equal $b_i$, and for $t(x)=1$ both equal
$u(g(x))$. Thus the homotopy given by the $h_i$ restricts to $U$.
Crucially, the new substitution $g\wedge t$ is independent of $i$
and $u$.

Form the presheaf equivalence relation $F$ on $U$ generated by pairs
of full cubes of the same dimension satisfying $q(i,u)=q(j,v)$.
Write $r\colon U\epito C=U/F$. In degree $\ell$ the relation is the
equivalence closure of
\[
                    \big((i,ug),(j,vg)\big)
\]
for all such pairs and common substitutions $g$ out of $B_\ell$.
By \eqref{I:slide} the homotopy sends a generator to the generator
with substitution $g\wedge t$, even if $i\ne j$. It therefore descends
to $C$. At time $1$ it is the identity. At time $0$ its image consists
of constant cubes on the vertices $r(i,b_i)$.

Let $J_C\subseteq C(B_0)$ be the image set of these vertices. Constant
cubes define $\disc J_C\into C$, since restriction to any vertex
recovers the original vertex. The initial map of the homotopy factors
through this subobject and fixes it. Lemma~\ref{lem:disc} now supplies
an operation on $C$. In particular no representatives of classes
of vertices have been chosen.

\smallskip
\noindent\emph{The remaining identifications.}
Let $v\colon C\to X$ be induced by $q|_U$. Define
\[
              A=v^{-1}(B),\qquad D=r(U\cap P),
\]
and let $K\subseteq C$ be generated by the $r(i,u)$ with $u$ full
and $q(i,u)\in B$. We claim
\begin{equation}\label{I:glue}
                  A=D\cup K,\qquad X\cong C\amalg_A B .
\end{equation}
For the first equality, a representative in $U$ of an element of $A$
is either nonfull, giving an element of $D$, or full, giving a generator
of $K$. Both subobjects lie in $A$.

For the pushout assertion, send a full cube of $S$ to its class in $C$
and a nonfull cube to its image in $B$, in each case followed by the
map to the pushout. Two full cubes with the same image in $X$ agree
by $F$. Two nonfull ones agree in $B$. For a mixed pair, the class
of the full cube lies in $A$ and is identified in the pushout with
the specified point of $B$. These rules commute with substitution.
The only change of case occurs when a full cube becomes nonfull, and
then the two prescriptions agree through $A$. We obtain a map out
of $S$ constant on the fibers of $q$. The induced map out of $X$
is inverse to the canonical map from the pushout, as is seen on
representatives in $U$ and $P$. In this proof we tested fullness of
a representative. Membership in $B$ need never be decided.

The homotopy of $C$ preserves $K$ by \eqref{I:slide} applied to its
generators. Taking the image of the initial vertices as for $C$ gives an
operation on $K$, also when $K$ is empty. Both $D$ and $D\cap K$ are
subquotients of $P$. For the latter use the inverse image of $D\cap K$
along $U\cap P\epito D$. Hence \eqref{I:small} supplies the smaller
presentations for these two recursive calls. Glue first along
$D\cap K$ to obtain an operation on $A$, then along $A$ to obtain
one on $X$.

The only recursive inputs were the specified presentations of
$B,D,D\cap K$. Each decreases the bound. For any given input these calls form
a finite tree. More explicitly, address the three children in the
displayed order by $0,1,2$. Starting at the root, form the inputs at
successive levels of the set of words of length at most $d$ on this
alphabet. Use ordinary degreewise images, inverse images and sets of
equivalence classes. Evaluate from the leaves up, using the two
fixed box fillers and the fixed boundary operation. This is recursion
on a finite set of levels for the given input. It defines a single
output, even though other filling operations may exist.
\end{proof}

In the interval example, $C=I$, $A=\partial I$ and $B=\one$. The
identification of endpoints occurs exactly at the last pushout in
\eqref{I:glue}.

\subsection{Reflection of lifting properties}

\begin{theorem}[Lifting reflection in IZF]\label{thm:reflection}
If $p\in\F$ and $Tp$ admits a boundary-filling operation, then
$p\in\M^\pitchfork$.
\end{theorem}

\begin{proof}
For any cubical set $X$, let
\[
 X_n=\im\left(\disc(X(B_n))\times yB_n\longrightarrow X\right).
\]
The projection $B_{n+1}\to B_n$ has a section, so each generator of
$X_n$ belongs to $X_{n+1}$. Every cube of dimension $n$ belongs to
$X_n$, whence $X=\bigcup_n X_n$.

Use \eqref{I:pres} with label set $X(B_n)$, every $Q_i=B_n$ and
$S$ the whole coproduct. Evaluation onto $X_n$ gives $q$.
Lemma~\ref{lem:family} with bound $2^n$ specifies an element of
$\G(X_n)$ as a function of $n$ and the fixed input operations.
Replacement gives the sequence required by Corollary~\ref{cor:glue},
hence an element of $\G(X)$. For $A\into C$ use this construction on
$A$ and $C$ and apply Lemma~\ref{lem:relative} with $n=0$.
Since $D_0=\one$ and $S_0=\varnothing$, this is precisely the
desired lift.
\end{proof}

The converse implication also holds in IZF. Transpose all boundary
problems for $Tp$ along $L\dashv T$ and take their coproduct. The
indexing collection is a set and the left leg is a coproduct of
$S_n\into D_n$, hence a monomorphism. One lift supplies the entire
operation. Also $\M^\pitchfork\subseteq\F$ since \eqref{I:box}
is a monomorphism.

\section{Relative paths and mapping spaces}\label{sec:paths}

We return to ZF. By Lemma~\ref{lem:horn} and the model structure on
simplicial sets, if $p\in\F\cap\W$ then $Tp$ is a trivial fibration
and admits a boundary-filling operation. Theorem~\ref{thm:reflection}
and its converse therefore give
\begin{equation}\label{I:acyclic}
                  \F\cap\W=\M^\pitchfork .
\end{equation}
We have yet to show that a monomorphism in $\W$ lifts against every
$p\colon E\to Y$ in $\F$. After applying $T$ we can solve the
simplicial problem. By adjunction the solution takes values in
\[
       D=Y\times_{RTY}RTE,\qquad d\colon D\to Y ,
\]
where the maps to $RTY$ are $\eta_Y$ and $R(Tp)$. We must return
from $D$ to $E$ without changing a prescribed lift on the subobject.
A homotopy inverse to $u=(p,\eta_E)\colon E\to D$ would give only
an extension up to homotopy on the subobject. We will use the path
itself.

\subsection{A span over the base}

The map $d$ belongs to $\F$ by Lemma~\ref{lem:horn} and
Proposition~\ref{prop:boxes}. Since $TR\cong\id$, we have $TD\cong TE$
with $Tu$ the identity under the identification. Form the vertical
path object of $D$ over $Y$ and pull it back at its initial end,
\[
 V=D^I\times_{Y^I}Y,\qquad P=E\times_{u,D,\ev_0}V.
\]
The map $Y\to Y^I$ gives constant paths. A point of $P$ consists of
$x$ in $E$ and a path in the fiber of $D$ starting at $u(x)$.
Write $\pi\colon P\to E$ for projection, $r\colon P\to D$ for evaluation
at the final end, and $j\colon E\to P$ for constant paths. Then
$\pi j=\id_E$ and $rj=u$.

\begin{proposition}\label{prop:path}
Both arrows in the span
\[
                        E\xleftarrow{\pi}P\xrightarrow{r}D
\]
belong to $\M^\pitchfork$.
\end{proposition}

\begin{proof}
For $\pi$ it suffices to prove the assertion for $\ev_0\colon V\to D$.
Its lifting problems against monomorphisms are exactly box problems
for $d$ at $0$ with base constant along $I$. This proves the claim.

For $r$ first observe that $V\to D\times_Y D$ lies in $\F$. Indeed,
transposing a box problem for this map gives a box problem for $d$
whose parameter inclusion is the pushout product of the old one
with $\partial I\into I$. The map $P\to E\times_Y D$ is a pullback
of this endpoint pair. The projection $E\times_Y D\to D$ is a pullback
of $p$. Thus their composite $r$ belongs to $\F$.

To use Theorem~\ref{thm:reflection} we calculate $Tr$.
For any simplicial set $Z$ and cubical set $K$ there is a natural
isomorphism
\begin{equation}\label{I:exp}
                       (RZ)^K\cong R(Z^{TK}).
\end{equation}
Indeed maps from $H$ to either side correspond to maps
$TH\times TK\to Z$, since $T$ preserves products. In the defining
pullback for $V$ the $Y$-coordinate of the path is fixed to be
constant. Substituting the formula for $D$ and using \eqref{I:exp}
gives
\[
 \begin{aligned}
 V&\cong Y\times_{(RTY)^I}(RTE)^I\\
  &\cong Y\times_{RTY}
       R\bigl((TE)^{\Delta[1]}\times_{(TY)^{\Delta[1]}}TY\bigr).
 \end{aligned}
\]
The map out of $Y$ on the first line takes $\eta_Y$ followed by
constant paths. Since $Tu$ is invertible, we obtain
\[
 TP\cong TV\cong (TE)^{\Delta[1]}\times_{(TY)^{\Delta[1]}}TY .
\]
Under these isomorphisms $Tr$ evaluates a vertical path at $1$.
A boundary problem for it is a prism problem for $Tp$ at $1$ with
constant base in time. The horn operation of Lemma~\ref{lem:horn}
and the finite prism construction give an operation for all such
boundaries. Theorem~\ref{thm:reflection} applies.
\end{proof}

\begin{corollary}\label{cor:llp}
Every $i\colon A\into C$ in $\M\cap\W$ has the left lifting property
against every $p\colon E\to Y$ in $\F$.
\end{corollary}

\begin{proof}
Let the top and bottom maps be $a\colon A\to E$ and $b\colon C\to Y$.
As $Ti$ is a trivial cofibration and $Tp$ a fibration, take
$w\colon TC\to TE$ with $w\,Ti=Ta$ and $Tp\,w=Tb$.
Set $h=(b,Rw\circ\eta_C)\colon C\to D$. Then $hi=ua$, so the
following square commutes.
\[
\begin{tikzcd}[column sep=3em]
 A\arrow[r,"ja"]\arrow[d,hook,"i"']&P\arrow[d,"r"]\\
 C\arrow[r,"h"']\arrow[ur,dashed,"\ell"]&D
\end{tikzcd}
\]
Proposition~\ref{prop:path} gives $\ell$. Now $\pi\ell$ is over $b$
and restricts to $\pi ja=a$.
\end{proof}

\subsection{Homotopy inverses over an arbitrary base}

Choose a section $s\colon D\to P$ of $r$ by lifting against
$\varnothing\into D$. Put $g=\pi s$. The path component of $s$ is a
homotopy $ug\simeq_I\id_D$ over $Y$. The two maps $su,j\colon E\to P$
have the same image $u$ under $r$. Lift against
$E\times\partial I\into E\times I$ with base $u\operatorname{pr}_1$
and project by $\pi$. This gives $gu\simeq_I\id_E$ over $Y$, proving
the last assertion of Theorem~\ref{thm:main}.

The section used to define $g$ was subject to no boundary condition.
To impose one, pass to spaces of lifts before taking a section. For a monomorphism $i\colon A\into K$ and maps
$k\colon K\to Y$, $a\colon A\to E$ with $pa=ki$, put
\[
 \Map_Y(K,E;a)=E^K\times_{E^A\times_{Y^A}Y^K}\one ,
\]
where the point is $(a,k)$. This cubical set parametrizes lifts of
$k$ extending $a$. Use the analogous notation for simplicial sets.

\begin{corollary}\label{cor:map}
For every $p\colon E\to Y$ in $\F$ and every $i,k,a$ as above,
triangulation induces a simplicial homotopy equivalence of Kan complexes
\begin{equation}\label{I:map}
          T\Map_Y(K,E;a)\longrightarrow\Map_{TY}(TK,TE;Ta).
\end{equation}
\end{corollary}

\begin{proof}
Apply the construction to our span with the indicated restrictions,
\[
 \Map_Y(K,E;a)\xleftarrow{\pi_*}\Map_Y(K,P;ja)
                  \xrightarrow{r_*}\Map_Y(K,D;ua).
\]
Both legs belong to $\M^\pitchfork$. Indeed, a lifting problem for
either leg against $U\into V$ transposes to one for the corresponding
leg of Proposition~\ref{prop:path} against
$(U\times K)\cup(V\times A)\into V\times K$. A lift automatically
lies over $Y$. The two outside objects are fibrant by the parameter
argument of Lemma~\ref{lem:horn} applied to $p$ and $d$ and pullback
along the given points. Hence their triangulations are Kan.

The map $\pi_*$ has section $j_*$, and $r_*$ has a section $s'$
by lifting against the empty subobject. For either leg $f$ with
section $t$, lifting against the two ends of the cylinder on its
domain gives $tf\simeq_I\id$ over its codomain. Thus $u_*=r_*j_*$
has homotopy inverse $\pi_*s'$, using $j_*\pi_*\simeq_I\id$ in one
composite and $s'r_*\simeq_I\id$ in the other. Applying $T$ preserves
these homotopies since it preserves products and $TI=\Delta[1]$.

Finally a family of maps to $D$ over $k$ is a family of maps to
$RTE$ over $\eta_Y k$, and the restriction over $A$ is $\eta_E a$.
By \eqref{I:exp} applied to $K$ and $A$, and preservation of
pullbacks by $R$, we get
\[
           \Map_Y(K,D;ua)\cong R\Map_{TY}(TK,TE;Ta).
\]
Under $TR\cong\id$ the map $Tu_*$ becomes \eqref{I:map}.
\end{proof}

In particular, with empty prescribed subobject, $Y=\one$ and a
fibrant target now denoted by $A$, we obtain
\[
                [K,A]_I\cong[TK,TA]_{\Delta[1]}
                        \cong [K,RTA]_I
\]
for every $K$. The brackets denote maps modulo interval homotopy.
Indeed $T(A^K)$ has vertices the maps $K\to A$ and edges their
$I$-homotopies, since $D_0=\one$ and $D_1=I$. It is Kan by
Lemma~\ref{lem:horn}, so passing to components gives precisely the
indicated quotient. The comparison is natural in $K$. The argument takes a section for
the problem at hand and requires no choice of sections natural in $p$.

\section{The model structure}\label{sec:model}

To construct the first factorization of $f\colon X\to Y$, take the
partial map classifier in the slice over $Y$. Explicitly, the elements
of $P_Y(X)$ at $B_m$ are triples
\[
 (b,S,x),\qquad b\colon yB_m\to Y,\quad S\subseteq yB_m,\quad
 x\colon S\to X,\quad fx=b|_S ,
\]
with the evident restriction by pullback. Total maps give a
monomorphism $X\into P_Y(X)$. A map $A\to P_Y(X)$ over $Y$ specifies
a subobject $U\subseteq A$ and an $X$-valued lift on $U$.
Indeed, $U$ consists of the generalized elements at which the given
sieve is maximal. The sieve at any other element is the pullback
of $U$. Along $A\into C$ over $Y$ the same $U$, now viewed as a
subobject of $C$, and the same lift define the desired extension.
Hence $P_Y(X)\to Y$ lies in $\M^\pitchfork$.

For the second factorization, factor $Tf$ in $\K$ as a trivial
cofibration $k\colon TX\to Z$ followed by a fibration $l\colon Z\to TY$.
Set
\[
     D_f=Y\times_{RTY}RZ,\qquad
     g=(f,Rk\circ\eta_X)\colon X\to D_f.
\]
By Proposition~\ref{prop:boxes} the projection $D_f\to Y$ lies in
$\F$. Under $TD_f\cong Z$ we have $Tg=k$, hence $g\in\W$.
Apply the first factorization to $g$,
\[
     X\xrightarrow{i} H\xrightarrow{q}D_f\longrightarrow Y,\qquad
     i\in\M,\quad q\in\M^\pitchfork.
\]
By \eqref{I:acyclic} and two-out-of-three, $i\in\W$. The composite
$H\to Y$ belongs to $\F$. Both factorizations are functorial, using
the functorial simplicial factorization and the indicated pullbacks
and partial map classifiers.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:main}]
The classes $\M,\F,\W$ are closed under retracts and $\W$ inherits
two-out-of-three from $W_s$. The factorizations, \eqref{I:acyclic}
and Corollary~\ref{cor:llp} give the weak factorization systems
\[
                   (\M,\F\cap\W),\qquad (\M\cap\W,\F).
\]
Indeed a map having the required lifting property against the opposite
class is a retract of the corresponding factor in its own factorization,
by a single lift. The presheaf category is complete and cocomplete.
This proves the model axioms.

By Lemma~\ref{lem:horn} and \eqref{I:acyclic}, $T$ preserves fibrations
and trivial fibrations. It also preserves cofibrations and trivial
cofibrations since it preserves monomorphisms and detects weak
equivalences by definition. Thus both adjunctions are Quillen
adjunctions. Applying $T$ to $LK\to X$ gives its adjoint $K\to TX$
up to $TL\cong\id$. Applying $T$ to $X\to RK$ gives its adjoint
$TX\to K$ up to $TR\cong\id$. In each case either map is a weak
equivalence precisely when its adjoint is. The counit $LTX\to X$
and unit $X\to RTX$ both become isomorphisms under $T$.
\end{proof}

\subsection{Intrinsic and classical descriptions}

Every $K$ is cofibrant. The inclusion of both ends of $K\times I$
is monic and the projection $K\times I\to K$ becomes the weak
equivalence $TK\times\Delta[1]\to TK$ under $T$. Thus $K\times I$
is a cylinder object. Between fibrant objects the weak equivalences
are precisely the $I$-homotopy equivalences, by the model category
Whitehead theorem. In particular a map can be tested entirely within
$\C$ by applying functorial fibrant replacement and checking for an
$I$-homotopy inverse.

In ZFC the simplicial structure is the ordinary Kan--Quillen structure.
The cubical structure then coincides with the test model structure by
the counit criterion of Streicher and Weinberger \cite[\S5]{SW}.
Indeed their type-theoretic structure has the monomorphisms and
open-box fibrations used here, and the counit condition is exactly
$LTX\to X$ in Theorem~\ref{thm:main}. Here we use the presentation by
presheaves on finite lattices and monotone maps \cite[Theorem 2.1]{Sattler}. The asphericity needed
in that criterion can be seen directly. For a finite lattice $Q$,
append its greatest element to every chain in $Q$, allowing repetitions.
This defines an endofunctor of the comma category $j\downarrow Q$
by extending each chain map to preserve the new last index.
The inclusions of the original chains and of the last vertex give
natural transformations to this endofunctor from the identity and
from a constant functor, respectively. The resulting two homotopies
contract the realization of $N(j\downarrow Q)$.

For completeness, this change of indexing category preserves the
test weak equivalences. For the extension $\widehat X$ of $X$ one has
\[
 \operatorname{Kar}(\D)/\widehat X \cong \operatorname{Kar}(\D/X).
\]
Both sides consist of elements fixed by an idempotent, with arrows
respecting the idempotents and the elements. For a small category
$H$ the comma category of $H\to\operatorname{Kar}(H)$ over $(c,e)$
is the full subcategory of $H/c$ on $f$ with $ef=f$. It is a retract
of $H/c$ by $f\mapsto ef$. Its nerve is therefore contractible.
Quillen's Theorem~A \cite{quillen} gives the required natural weak
equivalence on nerves of categories of elements.

\subsection{Forgetting degeneracies}

There is a related comparison obtained by restricting to chains and
retaining only injections between them \cite[slide 9]{Buchholtz}.
For the semisimplicial approach to localization see also
\cite[slides 29--37]{types}.
Write $U\colon\sSet\to\mathsf{Set}^{\Delta_+^{\op}}$ for the functor
forgetting degeneracies and $U_*$ for its right adjoint. The comparison
functor on cubes is then $M=RU_*UT$.

\begin{corollary}
In ZF, for every fibrant $A$ the unit $A\to MA$ is an
$I$-homotopy equivalence.
\end{corollary}

\begin{proof}
By Henry's comparison of weak model categories
\cite[Theorems 5.2.1 and 5.5.6(iv)]{Henry}, $U$ is both a left and a right
Quillen equivalence. Thus $UTA$ is fibrant since $TA$ is Kan,
and $U_*UTA$ is Kan as well. Apply the adjoint criterion to the
identity of $UTA$ with $TA$ cofibrant. It gives the weak equivalence
$TA\to U_*UTA$. On these bifibrant simplicial sets Henry's equivalences
are simplicial homotopy equivalences, as in $\K$
\cite[Proposition~2.4.5(iii)]{Henry}
\cite[Proposition~2.2.2 and Definition~2.2.3]{HenryKQ}. This map identifies
with $T(A\to MA)$. Since $MA$ is fibrant by
Proposition~\ref{prop:boxes}, the preceding cylinder description
gives the result.
\end{proof}

\section{The strength of separate horn filling}\label{sec:choice}

Write $\mathcal H(f)$ for the set of horn problems of a simplicial
map $f$ and $F_h$ for the set of fillers of $h$. A horn-filling
operation is an element of $\prod_{h\in\mathcal H(f)}F_h$. Its
existence is equivalent to lifting against every set-indexed coproduct
of horn inclusions, by taking the coproduct indexed by $\mathcal H(f)$
itself. Call $f$ \emph{pointwise Kan} if each $F_h$ is inhabited.
Already the nerves of groupoids distinguish the two requirements.

\begin{theorem}\label{thm:choice}
Over ZF the following statements are equivalent.
\begin{enumerate}[label=\textup{(\roman*)},nosep]
\item The axiom of choice holds.
\item Every pointwise Kan map admits a horn-filling operation.
\item $R$ carries every pointwise Kan map to an open-box fibration.
\item There exists a model structure on $\sSet$ whose cofibrations
are precisely the monomorphisms and in which every pointwise Kan map is a
fibration.
\end{enumerate}
\end{theorem}

\begin{proof}
Choice gives (ii) directly, and (ii) gives (iv) by taking $\K$.
Proposition~\ref{prop:boxes} identifies (ii) and (iii).

Let $a\colon E\epito B$ be any surjection. With $J$ as in
Proposition~\ref{prop:em}, consider
\[
                 f=J(1+a)\colon J(1+E)\longrightarrow J(1+B).
\]
Every horn in dimension at least two contains all vertices. In
dimension one only one vertex is missing, and it has a preimage
under $1+a$. Thus $f$ is pointwise Kan.

Now assume (iv). The map $J(1+S)\to\one$ lifts against every
monomorphism, by sending all missing vertices to the added basepoint.
Here excluded middle decides membership in the given subobject of
vertices.
It is therefore a trivial fibration in the hypothesized structure.
Applying this to $E$ and $B$ shows by two-out-of-three that $f$ is a
weak equivalence. It is a fibration by (iv), hence a trivial fibration.
Lifting against $\varnothing\into J(1+B)$ gives a section. In degree
zero its restriction to $B$ is a section of $a$. Every surjection
therefore splits.
\end{proof}

One can also obtain a section directly from a horn operation for
$f$. For each $b\in B$ lift the edge from the added basepoint to
$b$, prescribing the added basepoint as its source. The targets of
the lifted edges are the required values of the section. For a single
edge, surjectivity supplied all that was needed. For the family of
edges the missing data are precisely a choice function.

\begingroup
\small
\pdfbookmark[1]{References}{bibsection}

\endgroup

\begin{thebibliography}{CMS20}
\setlength{\itemsep}{2pt}

\bibitem[Buc26]{Buchholtz}
U.~Buchholtz. \emph{Of cubes and spaces, with and without the axiom of choice}. \href{https://ulrikbuchholtz.dk/ljubljana.pdf}{Lecture slides}, Ljubljana, 12 November 2026.

\bibitem[GSS22]{GSS}
N.~Gambino, C.~Sattler and K.~Szumi{\l}o. The constructive Kan--Quillen model structure: two new proofs. \emph{Q. J. Math.} \textbf{73} (2022), 1307--1373.
\href{https://doi.org/10.1093/qmath/haab057}{doi:10.1093/qmath/haab057}.
\href{https://arxiv.org/abs/1907.05394v3}{arXiv:1907.05394v3}.

\bibitem[Hen20]{Henry}
S.~Henry. Weak model categories in classical and constructive mathematics. \emph{Theory Appl. Categ.} \textbf{35} (2020), 875--958.
\href{https://arxiv.org/abs/1807.02650}{arXiv:1807.02650}.

\bibitem[Hen25]{HenryKQ}
S.~Henry. A constructive account of the Kan--Quillen model structure and of Kan's $\mathrm{Ex}^{\infty}$ functor. \emph{Cah. Topol. G\'eom. Diff\'er. Cat\'eg.} \textbf{66} (2025), 65--124.
\href{https://arxiv.org/abs/1905.06160}{arXiv:1905.06160}.

\bibitem[Mos20]{moss}
S.~Moss. Another approach to the Kan--Quillen model structure. \emph{J. Homotopy Relat. Struct.} \textbf{15} (2020), 143--165.
\href{https://doi.org/10.1007/s40062-019-00247-y}{doi:10.1007/s40062-019-00247-y}.

\bibitem[Qui73]{quillen}
D.~Quillen. Higher algebraic $K$-theory I. In \emph{Algebraic $K$-Theory I}, Lecture Notes in Mathematics \textbf{341}, Springer, 1973, 85--147.
\href{https://doi.org/10.1007/BFb0067053}{doi:10.1007/BFb0067053}.

\bibitem[Sat19]{Sattler}
C.~Sattler. \emph{Idempotent completion of cubes in posets}. Preprint (2019).
\href{https://arxiv.org/abs/1805.04126v2}{arXiv:1805.04126v2}.

\bibitem[Sat25]{types}
C.~Sattler. \emph{A constructive $\infty$-groupoid model of homotopy type theory}. \href{https://msp.cis.strath.ac.uk/types2025/slides/TYPES2025-slidesSattler.pdf}{TYPES 2025 lecture slides}, 13 June 2025.

\bibitem[SW21]{SW}
T.~Streicher and J.~Weinberger. Simplicial sets inside cubical sets. \emph{Theory Appl. Categ.} \textbf{37} (2021), 276--286.
\href{https://arxiv.org/abs/1911.09594}{arXiv:1911.09594}.
\end{thebibliography}
\end{document}